\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage{microtype,needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Af}{\mathbb A}
\newcommand{\Prj}{\mathbb P}

\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Div}{div}
\allowdisplaybreaks
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}

\hypersetup{pdftitle={Discrete restriction for ellipsoids in four variables},
pdfauthor={Ziming Wang},pdfsubject={Fourth moments for lattice points under a height inequality}}
\title{\bfseries Discrete restriction for ellipsoids in four variables}
\begin{document}
\maketitle
\vspace{-0.8cm}
\begingroup
\renewcommand\thefootnote{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 42B10. Secondary 11D45, 11G50, 11P21.\newline
\textit{Key words and phrases.} Discrete restriction, lattice points, additive energy, Vojta's inequality.}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
Assuming the rational-point case of the height inequality in OpenAI's
Theorem~A \cite{OAI} with empty boundary, we prove the four-dimensional
case of Bourgain's discrete restriction conjecture for spheres
\cite[Conjecture~1.1]{BD}. More generally, the $\ell^2$ to $L^4$ extension
norm for lattice points of any positive definite real ellipsoid in a box
of side $P$ in $\mathbb R^4$ is $O_\varepsilon(P^\varepsilon)$, uniformly
in the ellipsoid. A pair sum can have many representations. We bound
completions for which a secant direction has controlled projective height.
Choosing a pairing of greatest height makes this estimate applicable to both
pairs in the fourth moment.
\end{minipage}
\end{center}
{\small\linespread{0.96}\selectfont\tableofcontents}

\section{Introduction}\label{intro}
\subsection{Background and motivation}

For a positive integer $n$ let
$$
 \Lambda_n=\{x\in\Z^4:|x|^2=n\},\quad R=\sqrt n,\quad
 e(t)=\exp(2\pi\ii t).
$$
We give $\T^d=\R^d/\Z^d$ probability Haar measure.
For a finitely supported sequence on $\Z^d$ write
$$
 Ea(\theta)=\sum_{x\in\Z^d} a_x e(x\cdot\theta).
$$
In four variables the discrete restriction conjecture of Bourgain
\cite{Bo}, in the formulation of Bourgain and Demeter
\cite[Conjecture~1.1 in the preprint]{BD}, asks for
\begin{equation}\label{bourgain}
 \|Ea\|_{L^p(\T^4)}\lesssim_\eps R^{1-4/p+\eps}\|a\|_2,
 \quad \supp a\subset\Lambda_n,\quad 4\le p\le\infty .
\end{equation}
The critical estimate is the case $p=4$. If $a=\one_A$, its fourth
power counts the ordered solutions of
$x_1+x_2=x_3+x_4$ with $x_i\in A$. Denote this count by $E_{2,2}(A)$.
For $A\subset\Lambda_n$, Bourgain and Demeter \cite[Theorem~3.1]{BD}
obtained the exponent $7/3$ of $|A|$ up to a factor $R^\eps$.
Mudgal \cite[Theorem~1.2]{M} reduced this exponent to
$7/3-1/2766$. The target in \cite[Conjecture~1.1]{M} is $2$.
The question concerns all subsets of a shell and all choices of
coefficients. Counting quadruples on the full shell alone need not
control a sum with most of its mass on a much smaller set.

For a fixed sum, the representations on a sphere lie on a hyperplane
section. Some of these sections contain far more than $R^\eps$ lattice
points. We compare the projective height of the normal with that of a
chord on the section. Among the three ways to pair four signed points
of sum zero there is always one for which this comparison is favorable
in both directions.

\subsection{Main results}
We use the following height inequality, denoted by $(\mathrm V)$
over $\Q$ in Barreto and Price \cite{BP}. Given a smooth projective
geometrically integral variety $Y$ over $\Q$, a big line bundle $L$
on $Y$ and a rational $\delta>0$, there is a proper closed subset
$Z\subsetneq Y$ such that
\begin{equation}\label{V}
 h_{K_Y}(w)\le\delta h_L(w)+O_{Y,L,\delta}(1),
 \quad w\in Y(\Q)\setminus Z .
\end{equation}
This is \cite[Theorem~A]{OAI} for rational points over $\Q$ and
empty boundary. The discriminant and truncated counting terms
vanish. We retain \eqref{V} as an explicit hypothesis throughout.
In fact we only require $\delta=1$ for the pullback of a very ample
bundle under a map birational onto its image. The argument uses this
case twice, on two different families. For the first application we
give a proof of the curve estimate from \cite{BP} in the form needed
here. The second application concerns the directions of chords on
quadric surfaces.

\begin{theorem}\label{main}
Assume \eqref{V}. For every $\eps>0$, every $n\ge1$ and all complex
coefficients supported on $\Lambda_n$, \eqref{bourgain} holds.
For every integer $k\ge2$ and every nonempty $A\subset\Lambda_n$,
\begin{equation}\label{higher}
 E_{k,2}(A):=\#\{(x_1,\ldots,x_{2k})\in A^{2k}:
        x_1+\cdots+x_k=x_{k+1}+\cdots+x_{2k}\}
 \lesssim_\eps R^\eps |A|^{2k-2}.
\end{equation}
\end{theorem}

In particular \eqref{higher} gives the four-dimensional assertion
of \cite[Conjecture~2.3, (2.2) in the revised preprint]{M}. No squarefree or congruence
restriction on $n$ is required. The factor $R^\eps$ is part of the
conjecture under consideration.

\begin{theorem}\label{box}
Assume \eqref{V}. Let $P\ge2$, let $Q$ be any real positive definite
symmetric matrix of order four and let $c\in\R^4$, $\rho>0$.
For complex coefficients supported on
$$
 \{x\in[-P,P]^4\cap\Z^4:(x-c)^{\mathsf T}Q(x-c)=\rho^2\}
$$
we have
\begin{equation}\label{local}
                   \|Ea\|_{L^4(\T^4)}\lesssim_\eps P^\eps\|a\|_2 .
\end{equation}
The constant is independent of $Q,c$ and $\rho$.
\end{theorem}

For arbitrary real points on the three-sphere the estimate of
Wang \cite[Theorem~1.1]{W} has the form $|A|^{7/3}$ times a power of the logarithm.
See also Peng, Tang and Zheng \cite{PTZ}.
Theorem~\ref{box} uses the size of a lattice box, which is
not controlled by the number of points. In particular it does
not give a quadratic energy bound for arbitrary real point sets.

\medskip
\noindent\textit{Choice of a pairing.}
For a nonzero integral vector $v$ write
$$
 H([v])=\frac{\max_i|v_i|}{\gcd(v_1,\ldots,v_4)}.
$$
For fixed $a,b\in\Lambda_n$, the number of ways of writing $s=a+b$
as $x+y$ can be large even for $s\ne0$. For instance, $s=(2,0,0,0)$
leaves the equation $x_2^2+x_3^2+x_4^2=n-1$.
For $s\ne0$ and $a\ne b$ we show instead that
\begin{equation}\label{idea}
 \#\{x\in\Lambda_n:s-x\in\Lambda_n,\ x\ne a,\
       H([x-a])\le H([s])\}\lesssim_\eps (2+R)^\eps .
\end{equation}
Given a zero sum of four signed points, choose a pairing of greatest
height. The difference $x-a$ in \eqref{idea} then represents another
pairing. Thus the extra height condition costs nothing in the
fourth moment.

The proof of \eqref{idea} compares the direction of a secant through
a marked point with the normal to a hyperplane section. In a fibre
power the first direction enters with a negative sign and the
second with a positive sign in a lower bound for the canonical height.
The signs are what allow the comparison in \eqref{idea}.
The use of several samples with a common height and of a congruence
hyperplane follows the method of Barreto and Price
\cite[Sections~4--5]{BP}. A common height for lattice triples appears also
in \cite{triples}. The new feature here is the blow-up of a marked section
before imposing the congruence. It keeps the height of the secant in the
estimate, with a sign opposite to that of the normal. In particular the
argument never requires a uniform bound for the full hyperplane section.

\subsection{Organization}
Section~\ref{pair} reduces the two theorems to a directional count on
rational quadrics. Section~\ref{forms} calculates a relative differential
on a marked surface. We use it on a fibre power in Section~\ref{height}
and prove the count by imposing a common congruence in
Section~\ref{congruence}. Section~\ref{more} gives bilinear estimates
and examples showing the need for the dependence on the height ratio.
The appendix proves the uniform estimate for curves used in the reduction.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item A subscript on $\lesssim$ lists allowed dependencies of the constant.
The parameter $\eps>0$ may be decreased when absorbing fixed powers.
For divisors, $\sim$ denotes linear equivalence.
\item For a symmetric matrix $Q$, write $Q(x)=x^{\mathsf T}Qx$ and
$Q(x,y)=x^{\mathsf T}Qy$.
\item All heights denoted by $h$ are logarithmic. We use additivity
and functoriality up to bounded functions, as well as the lower bound
for an effective divisor off its support \cite{HS}.
\item The degree of a closed set is the sum of the projective degrees of
its geometric irreducible components, including isolated points.
\end{itemize}

\section{Pairings and the directional count}\label{pair}
\subsection{The count for a rational quadratic form}

Let $Q$ be rational positive definite. Use elimination in the fixed
coordinate order to write
$$
 Q=U^{\mathsf T}\operatorname{diag}(d_1,d_2,d_3,d_4)U
$$
with $U$ rational upper triangular with diagonal entries one and
$d_j>0$ rational. For $v\in\Q^4\setminus\{0\}$ define
\begin{equation}\label{dir}
 \psi_Q(v)=[d_j(Uv)_j^2]_{j=1}^4,\quad
 h_Q(v)=\tfrac12 h(\psi_Q(v)),\quad H_Q(v)=\exp h_Q(v).
\end{equation}
These quantities depend only on $[v]$. For the identity matrix
$H_Q(v)=H([v])$.

\begin{proposition}\label{count}
Assume \eqref{V}. Let $P\ge2$. Suppose that the entries of $Q$
and the positive rational number $n$ have numerator and denominator
of absolute value at most $P$. Let $a,b\in[-P,P]^4\cap\Z^4$ satisfy
$Q(a)=Q(b)=n$, $a\ne b$, $s=a+b\ne0$. For each $K\ge1$ the number of
$x\in[-P,P]^4\cap\Z^4$ satisfying
\begin{equation}\label{conditions}
 Q(x)=Q(s-x)=n,\quad x\ne a,\quad H_Q(x-a)\le K H_Q(s)
\end{equation}
is at most $C_\eps KP^\eps$.
\end{proposition}

Taking $P$ to be the square of $2+R$ in the identity case, and
decreasing the small exponent, gives \eqref{idea}.
We may replace the height and box limits in Proposition~\ref{count}
by $P^C$ for any fixed $C\ge1$, with the constant then depending
on $C$. This follows by using $\eps/C$ in the proposition.

\subsection{A weighted estimate}
We first work with the centered rational data of Proposition~\ref{count}.
For four nonnegative weights $f_i$ on the points in the box with
$Q(x)=n$, we show that
\begin{equation}\label{four}
 \sum_{z_1+z_2+z_3+z_4=0}\prod_{i=1}^4 f_i(z_i)
             \lesssim_\eps P^\eps\prod_{i=1}^4\|f_i\|_2 .
\end{equation}
If two entries are opposite then the other two are opposite.
Two applications of Cauchy--Schwarz suffice. If two entries agree,
the other two must both be their negatives by strict convexity.
We may therefore assume no two entries are equal or opposite.

Choose $j\in\{2,3,4\}$ maximizing $H_Q(z_1+z_j)$, breaking ties
by the smallest index. Write $k,l$ for the other indices in increasing
order. For this fixed choice consider the relation between the ordered
pairs $(z_1,z_j)$ and $(z_k,z_l)$ given by the zero sum and the
choice of $j$. Each row has $O_\eps(P^\eps)$ entries by
Proposition~\ref{count} with $a=z_1,b=z_j,x=-z_k,K=1$, since
$$
 H_Q(-z_k-z_1)=H_Q(z_1+z_k)\le H_Q(z_1+z_j).
$$
The column bound is the same. Take $a=z_k,b=z_l,x=-z_1$ and use
$H_Q(z_k+z_l)=H_Q(z_1+z_j)$. In each case the fourth point is
determined. For clarity, write $\mathcal R_j$ for this relation and
let $M$ bound the number of entries in any row or column. Then
$$
 \sum_{\mathcal R_j}\prod_{i=1}^4 f_i(z_i)
 \le \left(\sum_{\mathcal R_j} f_1(z_1)^2 f_j(z_j)^2\right)^{1/2}
      \left(\sum_{\mathcal R_j} f_k(z_k)^2 f_l(z_l)^2\right)^{1/2}
 \le M \prod_{i=1}^4\|f_i\|_2.
$$
This proves \eqref{four} upon summing over $j$.
Orthogonality, absolute values and reflection of the last two
weights now give \eqref{local} for these rational data. The
reflection preserves the centered ellipsoid and the box.

\subsection{A uniform curve bound}
The following curve estimate is a special case of
\cite[Theorem~1.3 and Lemma~2.3]{BP}. We include the reduction from
\eqref{V} in the appendix so that the dependence of the constant on
the degree, as opposed to the heights of the equations, is explicit.

\begin{lemma}\label{curve}
Assume \eqref{V}. Let $Z\subset\Af^4$ be a closed set defined over
$\Q$ of dimension at most one and degree at most $D$, contained after base change to $\C$ in the
zero locus of a real positive definite ellipsoid equation. Then
$$
 \#(Z(\Z)\cap[-P,P]^4)\lesssim_{\eps,D} P^\eps,\quad P\ge2 .
$$
\end{lemma}
The geometric condition excludes all real points at infinity.
It forces at least two geometric points above infinity on the smooth
model of any curve component defined over $\Q$. This will supply a
logarithmic differential in the proof of Lemma~\ref{curve}.

\subsection{Passing to real data}
Let $A$ be the support in Theorem~\ref{box}. Assume $|A|\ge2$.
Let $\mathcal I$ be the space of real polynomials of degree at most
two vanishing on $A$. Its equations in the fifteen coefficients
are integral with entries $O(P^2)$.
If $\dim\mathcal I=1$, maximal minors of fourteen independent rows
give a defining polynomial of height at most a fixed power of $P$.
Choose its sign so the quadratic part is positive definite.
Completing the square gives a rational center and a positive rational
squared radius with the same type of height bound. Subtract the
center and multiply by a common denominator. The integral points
so obtained and the new squared radius are bounded in height by
a fixed power of $P$. Equality of two pair sums is preserved.
The centered rational case gives \eqref{local}.

Suppose $\dim\mathcal I\ge2$. Since $\mathcal I$ is defined over
$\Q$, it contains a polynomial $q$ with rational coefficients and
positive definite quadratic part, by approximation within the nullspace of the rational evaluation
matrix. Positivity is open in the space of real symmetric matrices.
Its zero set
is an ellipsoid of positive radius, as it contains two distinct
points. Write its equation as $Q(x-c)=\rho^2$, with the new data
rational apart from a possible square root in $\rho$. We need no
height bound for these data. Choose a second rational polynomial
$q'\in\mathcal I$ independent of $q$. The first polynomial is
irreducible over $\C$, since a product of two linear polynomials
has quadratic part of rank at most two. Hence
$Z=\{q=q'=0\}$ has dimension at most two and degree at most four.

For $s\in A+A$, $s\ne2c$, the first member of a pair with sum $s$
belongs to
$$
 Z\cap H_s,\quad
 H_s=\{x:Q(s-2c,x-c)=Q(s-2c)/2\}.
$$
A two-dimensional component of $Z$ cannot lie in two different
real hyperplanes. Parallel distinct hyperplanes are disjoint. In
the other case their intersection is the complexification of a real
affine plane. A closed irreducible surface in this plane is the entire
plane, whereas its real lines cannot lie on a positive definite
ellipsoid. Distinct $s$ give distinct $H_s$, since proportional
normals force proportional $s-2c$ and the right hand side is
quadratic and nonzero. Thus, apart from at most five sums including
$2c$, Lemma~\ref{curve} bounds the pair count by $O_\eps(P^\eps)$.
By Cauchy--Schwarz the contribution of those nonexceptional sums
to $\sum_s|(a*a)(s)|^2$ is at most
$C_\eps P^\eps\sum_s (|a|^2*|a|^2)(s)$.
For each exceptional sum use $|(a*a)(s)|\le\|a\|_2^2$.
This proves Theorem~\ref{box} subject to Proposition~\ref{count}.

\subsection{The sphere}
Taking the identity form proves \eqref{bourgain} at four.
For the supremum norm use
$\#\Lambda_n\lesssim_\eps R^{2+\eps}$, by fixing the first two
coordinates and using the sum of two squares bound for the rest.
Cauchy--Schwarz and interpolation give \eqref{bourgain} for every
$p\ge4$. Indeed, $\|Ea\|_\infty\lesssim_\eps R^{1+\eps}\|a\|_2$,
and the power of the fourth norm in the interpolation inequality
is $4/p$. When $n=1$ the shell has bounded cardinality. For $k\ge2$,
$$
 E_{k,2}(A)=\|E\one_A\|_{2k}^{2k}
 \le |A|^{2k-4}\|E\one_A\|_4^4 .
$$
This gives \eqref{higher} on decreasing the small exponent and
proves Theorem~\ref{main} subject to the same proposition.

\section{A differential estimate on the quadric surface}\label{forms}
\subsection{The marked surface}
Fix the data of Proposition~\ref{count}. Write
\begin{equation}\label{surface}
 V=\{x\in\Af^4:Q(x)=n,\ Q(s,x)=Q(s)/2\}.
\end{equation}
Its second equation together with the first gives $Q(s-x)=n$.
After subtracting $s/2$ we obtain a ternary quadratic form on
$s^\perp$ with value $n-Q(s)/4$. The form is nonsingular and the
value is nonzero, since $Q(s)\ne0$ and $4n-Q(s)=Q(a-b)\ne0$.
Thus $V$ is a smooth geometrically integral surface with a marked
point $a$.

We allow the parameters $Q,n,a,b$ to vary over a smooth integral
base in characteristic zero, keeping the two nonvanishing conditions
and the invertibility of $Q$ and its leading principal minors.
Let $\eta_Q$ be the relative residue of the four coordinate
differentials along the two equations in \eqref{surface}.
Equivalently, wedging a lift with the differentials of the two
left sides gives the coordinate volume form up to sign, modulo
differentials from the base. The form is regular and nowhere zero
on the smooth affine surface. Terms from the base will disappear
upon wedging with a top form there.

\subsection{Logarithmic orders}
At a geometric prime divisor write $\nu$ for the order of a rational
function and $\nu(v)$ for the minimum of the orders of the entries
of a vector $v$, with $\nu(0)=+\infty$. In a basis consisting of
$\dd t/t$ for a local parameter $t$ of the divisor and differentials
of coordinates along it, the order of a differential form is the
minimum order of its coefficients. We call this its logarithmic order.
The order of $\dd f$ in this basis is at least $\nu(f)$, by writing
$f$ as a power of $t$ times a unit. In particular $\dd\log f$
has nonnegative logarithmic order if $f$ is nonzero.
For a top form its logarithmic order is its ordinary order plus one.

We may make finite extensions of function fields for the calculation.
The logarithmic order of a top form in the extension is multiplied
by the ramification index. Indeed $t$ becomes a power of a uniformizer
times a unit, and the residue field extension is separable. One
can use differentials of a separating transcendence basis along
the divisor and the logarithmic differential of the uniformizer.
The resulting order comparison for the full top form descends to
the original field.

\subsection{The identity form}
First take $Q=I$. We prove that, modulo base differentials, the
relative form admits a representative of logarithmic order at least
\begin{equation}\label{basic}
                         \nu(x-a)-\nu(s).
\end{equation}
The calculation may be made in the function field of a fibre power,
with $x$ any one sample. Choose $k$ with $\nu(s_k)=\nu(s)$ and use
the linear equation to eliminate $x_k$. This gives a residue factor
$1/s_k$. In the three remaining coordinates the quadratic part of
the first equation has matrix $I+u u^{\mathsf T}$, with
$u=(s_j/s_k)_{j\ne k}$. Its entries are integral for $\nu$ and its
reduction has rank at least two, since the correction has rank at
most one. This rank statement still holds when the reduced normal
is isotropic, a possibility for divisorial valuations over a complex
point. It would not be sufficient to choose a predetermined pair of
the free coordinates in what follows.

Make a constant invertible change to coordinates $y_1,y_2,z$ in
these three variables such that the binary quadratic part in
$y_1,y_2$ has matrix $B$ with determinant a unit. Such a pair of
directions exists over the residue field by the rank bound. It can
be chosen over the constants since the nonvanishing condition is
polynomial and the constant field is infinite. In particular $z$
is a constant linear form on the three original free coordinates.
Complete the square in $y_1,y_2$ and factor the binary form after
a finite extension. The equation becomes
$$
                      \ell_1\ell_2=F(z).
$$
To see this, write the quadratic equation as
$y^{\mathsf T}By+2b(z)^{\mathsf T}y+c(z)=0$. The substitution
$y'=y+B^{-1}b(z)$ leaves the right side
$F(z)=b(z)^{\mathsf T}B^{-1}b(z)-c(z)$. Over a splitting field write
$(y')^{\mathsf T}By'=\ell_1\ell_2$.
The linear part of the change to $\ell_1,\ell_2$ has determinant
with square $-4\det B$. Also $F$ has nonzero quadratic coefficient
by nonsingularity of the ternary form. The residue can therefore
be written, up to a nonzero constant and modulo base differentials,
as
\begin{equation}\label{factor}
 \eta_I=\frac{c_0}{s_k\sqrt{\det B}}\,
               \dd\log\ell_1\wedge\dd(z(x)-z(a)).
\end{equation}
In fact the residue in the two new variables uses the derivative
$\ell_1$ in the second variable. Terms in $\dd z$ from the translation
vanish in the wedge, and $\dd z(a)$ is from the base.
Since $\nu(z(x)-z(a))\ge\nu(x-a)$, this proves \eqref{basic}.

\subsection{Changing the quadratic form}
Take $A=\operatorname{diag}(\sqrt{d_j})U$ with $U,d_j$ from
\eqref{dir}. Work temporarily over the finite extension containing
these square roots. With primed coordinates $x'=Ax$, $s'=As$,
$a'=Aa$, the two defining equations in \eqref{surface} become the
identity-form equations. Their functions are unchanged under the
substitution. The relative volume form is multiplied by $\det A$,
so the pullback of $\eta_I$ is $(\det A)\eta_Q$.
Consequently each sample contributes the logarithmic lower bound
\begin{equation}\label{transformed}
 \nu(A(x-a))-\nu(As)-\nu(\det A).
\end{equation}
We will apply this estimate only after taking the wedge over all
samples and with a base form. Squaring the direction coordinates as
in \eqref{dir} allows us to work with divisors over $\Q$.
The height hypothesis is used only over $\Q$.

\section{The height of a fibre power}\label{height}
\subsection{A sequence of marked surfaces}

Suppose Proposition~\ref{count} fails. There is a sequence with
$P\to\infty$ for which the sets $\mathcal A_P$ of points in
\eqref{conditions} have cardinality $N\ge K P^\gamma$ for some
fixed $\gamma>0$. Since $K\le N\le(2P+1)^4$, we can take a
subsequence on which
$$
                    \log K=(\alpha+o(1))\log P,\quad 0\le\alpha\le4 .
$$
For each fixed $d$, uniformly for polynomials of degree at most $d$
not vanishing identically on $V$, we have
\begin{equation}\label{nc}
 \#\{x\in\mathcal A_P:F(x)=0\}=o(N).
\end{equation}
For rational polynomials this follows from Lemma~\ref{curve} with
exponent $\gamma/2$, since the section has degree at most $2d$.
For a complex polynomial choose a rational one vanishing on the
same sample points and nonzero on $V$. Such a polynomial exists by
linear algebra since both the vanishing conditions and the space of
polynomials vanishing identically on $V$ are rational.

Take a rationally defined closed subvariety $T$ of least dimension
containing infinitely many of the parameters $(Q,n,a,b)$ and pass
to the subsequence of these terms. It is geometrically integral
and each proper closed subset contains only finitely many of the
parameters. Indeed a proper geometric subset containing infinitely
many would give a rationally defined one by taking the Zariski closure
of those rational points. Use a smooth affine open $T^\circ$ where
the nonvanishing conditions of Section~\ref{forms} hold, shrinking
it finitely many times if needed. The family $V\to T^\circ$ defined
by \eqref{surface} is smooth with geometrically integral fibres and
has the section $x=a$. Fix a smooth projective compactification
$\overline T$ and a rational top form $\beta$ regular and nonvanishing
on $T^\circ$. Choose an effective divisor $B_0$ on $\overline T$
with support equal to the complement of $T^\circ$ and multiplicities sufficient
to clear the poles of $\beta$. One can choose the compactification
by resolution \cite{Hir} with divisorial boundary.

For every fixed divisor on $\overline T$, the height on our parameters
is bounded above by $C\log P+O(1)$, using the fixed rational map to
the projective model and the height bound on the parameters.
The constants for the base are fixed before the number of samples
is chosen.

\subsection{Blowing up the marked section}
Take $m\ge2$ and use $x_i$ for sample vectors in the $m$-fold
fibre power. Blow up the section $x=a$ on the original family
and form the fibre power of this blow-up over $T^\circ$.
Equivalently, blow up the $m$ loci $x_i=a$ successively in the
separate factors. The result $U_m$ is smooth since locally along
the section we are blowing up the origin in a smooth family of
two-dimensional coordinate spaces. Its map to the original affine
fibre power is proper. Let $E_i$ be the pullback of the exceptional
divisor in factor $i$.

On $U_m$ the direction maps $\psi_Q(x_i-a)$ are morphisms.
Indeed the difference coordinates generate the ideal of the section.
Dividing by its exceptional factor leaves coordinates with no common
zero. The invertible transformation $U$ in \eqref{dir}, squaring and
multiplication by the units $d_j$ leave this property unchanged.
Take a smooth projective model $W_m$ containing $U_m$ on which
these maps, $\psi_Q(s)$, the map $f$ to $\overline T$ and the map
$$
                  G=[1:x_1:\cdots:x_m]
$$
extend to morphisms. Take the graph closure and resolve outside $U_m$.
Write $B_\infty=G^*(X_0=0)$. The complement of $U_m$ lies over the
boundary of $T^\circ$ or in $B_\infty$. Indeed, over the good base
and finite coordinates the map to the affine fibre power extends,
and $U_m$ is proper over it. Equivalently one can use the valuative
criterion at the generic point of each divisor, which suffices below.

For $v=s$ or $x_i-a$, let $C_Q(v)$ have coefficient at $\nu$ given by
$$
 \min_j\nu(d_j(Uv)_j^2).
$$
This divisor need not be effective on $W_m$. It is the principal
divisor of any nonzero entry of the coordinate list minus the
pullback of the corresponding coordinate hyperplane. In particular
\begin{equation}\label{sign}
 C_Q(v)\sim -\psi_Q(v)^*\mathcal O(1),\quad
 h_{C_Q(v)}=-2h_Q(v)+O_m(1).
\end{equation}
Here $\sim$ denotes linear equivalence. The coefficient equals
$2\nu(Av)$ in the extension of Section~\ref{forms}, with the usual
division by the ramification index for the order downstairs.
Indeed, for any nonzero entry $f_j=d_j(Uv)_j^2$, the pullback of
the $j$th coordinate hyperplane has multiplicity
$\nu(f_j)-\min_l\nu(f_l)$. This also explains the negative sign in
\eqref{sign} even when some coordinates of the map have poles.

\subsection{The canonical height}
Consider the rational top form
$$
           \Omega=f^*\beta\wedge\eta_{Q,1}\wedge\cdots\wedge\eta_{Q,m}.
$$
We have the divisor inequality
\begin{equation}\label{div}
\begin{aligned}
 2\Div(\Omega)-\sum_{i=1}^m C_Q(x_i-a)+m C_Q(s)
 +m\Div(\det Q)+2B_\infty+4 f^*B_0\ge0 .
\end{aligned}
\end{equation}
To see this on the boundary, use \eqref{transformed} for each sample.
The base form costs at most $f^*B_0$ in logarithmic order.
The determinant term follows from $(\det A)^2=\det Q$.
Only the exterior product of all the relative forms with the top
form from the base is used here. For a fixed divisor the chosen lifts
may differ from regular lifts by terms containing base differentials,
which vanish in this product. After taking the product one divides
the logarithmic order in the splitting field by the ramification index.
Passing from logarithmic order to ordinary order then costs one for the
entire wedge before doubling. This is covered by
$B_\infty+f^*B_0$ on the boundary.

On $U_m$ the form before the blow-ups is regular and nowhere zero.
The section in each factor has codimension two. The canonical divisor
formula for a smooth blow-up gives $\Div(\Omega)=\sum_i E_i$ there,
while $C_Q(x_i-a)=2E_i$. The other terms vanish. This verifies
\eqref{div} also at the marked section and shows that the effective
divisor is avoided by our samples.

The coordinates of each integral sample have modulus at most $P$,
so $h_{B_\infty}\le\log P+O_m(1)$ for the entire tuple. Using
\eqref{sign} in \eqref{div} and the bounded height of a principal
divisor away from its support gives
\begin{equation}\label{keyheight}
\begin{aligned}
 h_{K_{W_m}}&\ge m h_Q(s)-\sum_{i=1}^m h_Q(x_i-a)
                   -C_1\log P-O_m(1)\\
             &\ge -m\log K-C_1\log P-O_m(1).
\end{aligned}
\end{equation}
The constant $C_1$ is independent of $m$. In detail, the height
of $m\Div(\det Q)$ is $O_m(1)$ away from its support. The two
nonprincipal boundary terms cost $h(G)+2h_{B_0}(f(w))$ after
division by two. The point $G(w)$ is represented by a single
integral vector whose first entry is one. This is why its height
bound has no factor of $m$. For $K=1$ the directional
part of the lower bound is nonnegative. The use of the blow-ups
inside the good affine family is essential here. A separate boundary
cost for each marked point would be too large.

\section{A common congruence and the proof of the count}\label{congruence}
\subsection{Transverse reduction}
Fix $\alpha<\lambda<\mu<\alpha+\gamma$. We give the details of
the congruence argument of \cite[Lemma~4.1]{BP} since the lower
limit for $\lambda$ here comes from \eqref{keyheight}.
For each fixed $d$ and all large $P$ there are a prime
$P^\lambda\le p\le P^\mu$ and an affine hyperplane modulo $p$
such that the following samples span the space of evaluation
vectors of degree at most $d$ on $V$:
the samples reducing to good points different from $a$, lying in
the hyperplane modulo $p$ and with embedded fibre tangent plane not
contained in it. We can omit any fixed finite set of primes.

Work over the fixed smooth open after inverting finitely many primes,
so that the family and the section have good models. We may restrict
the base to a principal open within an affine chart. Each sample
is bad at only $O(1)$ primes of the interval, counting both bad
base reduction and coincidence with $a$. Indeed the nonzero values
of the fixed denominators and open conditions have numerator and
denominator at most a fixed power of $P$. The same bound holds for a
nonzero coordinate of $x-a$. Thus if $b_p$ counts bad samples,
$\sum_p b_p(\log p)/p=o(N)$ on this interval.

Let $h$ be the dimension of the evaluation space at degree $d$
and choose $L_0>4h^2$, using a common upper bound for $h$.
Write $B_p$ for the number of samples belonging to residue classes
with more than $N/(L_0p)$ members. We show that for some $p$,
$B_p+b_p<N/2$. For an auxiliary fixed large $k$, the dimension
$h_k$ of the degree-$k$ evaluation space is at least
$\binom{k+2}{2}$ by algebraic independence of two coordinates.
Take a monomial basis of the polynomial functions of degree at most
$k$ on the surface. Choose $h_k$ samples uniformly without replacement.
The evaluation determinant is nonzero with probability $1-o(1)$ by
successively revealing rows and using \eqref{nc}. Let $c_p$ count
the chosen samples minus the number of distinct residue classes they
occupy. When the determinant is nonzero, subtraction of rows in
each class and the determinant bound give
$$
                  \sum_p c_p\log p\le h_k k\log P+O_k(1).
$$
Even when the determinant vanishes the left side is $O_k(\log P)$
by summing over pairs of different samples and using a nonzero
coordinate difference for each pair.

Partition each heavy class into pieces of sizes between
$N/(2L_0p)$ and $2N/(L_0p)$, possible since $N/P^\mu\to\infty$.
Splitting can only decrease the repeated count. If $Z$ of the
chosen samples are in a given piece of size $b$, then
$$
 (Z-1)_+\ge\binom Z2-\binom Z3,\quad
 \mathbb E\binom Zi=\frac{\binom{h_k}i\binom bi}{\binom Ni}.
$$
The expectation of the cubic term is $o(1)$ times that of the
quadratic term uniformly for fixed $k$. Summing gives
$\mathbb E c_p\gtrsim h_k^2 B_p/(L_0 pN)$. Comparing with the
expected determinant bound and using
$\sum_p(\log p)/p=(\mu-\lambda+o(1))\log P$ proves the assertion
on taking $k$ large enough, since $k/h_k\to0$.
More explicitly, if every prime failed, then
$$
 \sum_p \frac{B_p\log p}{Np}
 \ge \frac12\sum_p\frac{\log p}{p}
                  -\sum_p\frac{b_p\log p}{Np}
 \ge \left(\tfrac12(\mu-\lambda)+o(1)\right)\log P .
$$
The expected determinant inequality bounds the same sum by
$O(L_0 k/h_k)\log P+o_k(\log P)$, with an absolute constant
in the first term. We choose $k$ after $L_0,\lambda,\mu$, and
only then send $P$ to infinity.

Remove the bad samples and heavy classes for this prime, leaving
$N'\ge N/2$ samples. We give the normalization argument for the remaining degree-$d$
evaluation vectors $v_i\in\C^h$ as in \cite[(4.8)]{BP}. By \eqref{nc}
each linear hyperplane contains fewer than $N'/h$ of these vectors
for large $P$. They are all nonzero because one may test the
constant polynomial. We seek $g\in\mathrm{SL}_h(\C)$ such that
$u_i=gv_i/|gv_i|$ satisfy
$$
                     \sum_i u_i u_i^*=(N'/h)I .
$$
For $h=1$ there is nothing to prove. Otherwise minimize
$\sum_i\log|gv_i|$. If the largest singular value $M$ tends to infinity,
pass to a subsequence along which a corresponding right singular vector
converges to $v$. All but $r<N'/h$ of the $v_i$ have nonzero inner
product with $v$. For these $|gv_i|\gtrsim M$, and for the others
$|gv_i|\ge M^{1-h}|v_i|$ by the determinant constraint. Thus the
functional is bounded below by $(N'-hr)\log M+O(1)$ along this
subsequence. The constants here may depend on this finite configuration.
It follows that a minimizer exists, since the sublevel sets are compact.
Differentiating along $\exp(tH)g$ for every trace-zero Hermitian matrix
$H$ shows that the displayed sum of outer products is scalar. Its trace
determines the scalar.

Choose an affine linear form with independent uniform coefficients, including its constant term, over $\mathbb F_p$. Sum the
matrices $u_i u_i^*$ over samples on which the form vanishes modulo
$p$. The expectation is $N'I/(ph)$. The expected squared Frobenius
deviation is at most $N'N/(L_0p^2)$, by pairwise independence for
distinct residue classes and the bound on each class size.
Indeed, in a class of size $m_c$ the Frobenius norm of the sum
of outer products is at most $m_c$. Thus the variance is at most
$p^{-1}\sum_c m_c^2\le N'N/(L_0p^2)$.
Delete nontransverse zeros. Their expected trace contribution is
$N'/p^3$, since vanishing on a tangent plane imposes three independent
conditions. Thus the expected operator norm of the total error is
at most
$$
                 \frac{N'}p\left(\sqrt{2/L_0}+p^{-2}\right)
                 <\frac{N'}{ph}.
$$
Some choice leaves a positive definite matrix. The corresponding
samples have the asserted spanning property.

\subsection{Incidence and the height inequality}
We now use \cite[Section~5]{BP} with the height bound
\eqref{keyheight}. On $W_m\times(\Prj^4)^\vee$ use the open set
where the base and samples are in the smooth affine family, no
sample equals $a$, and the hyperplane contains none of the $m$
embedded tangent planes. The incidence condition that all $m$
samples belong to the hyperplane is smooth of codimension $m$
there. The differentials in the separate fibre directions are
independent even if some samples coincide.
Blow up the closure of this incidence and resolve, preserving the
blow-up on the open. Denote the resulting smooth projective variety
by $Y$. With pullbacks understood, its canonical class is
\begin{equation}\label{KY}
 K_Y\sim K_{W_m}-5\check H+(m-1)E+F,
\end{equation}
where $\check H$ is the dual hyperplane class, $E$ the closure of
the exceptional divisor over the open, and $F$ effective and supported
off the inverse image of that open. This follows from the smooth
blow-up formula on the open and the effectiveness of the relative
canonical divisor for a birational morphism of smooth varieties.

Take a fixed very ample class $A_0$ on $\overline T$ and denote
by $H_G$ the hyperplane pullback under $G$. The pullback of
$H_G+f^*A_0+\check H$ is big since the combined map remembers the
base, samples and hyperplane on a dense open. Apply \eqref{V} on
$Y$ to this bundle with $\delta=1$. For the tuples of interest the
height of this bundle is at most $C_2\log P+\check h+O_m(1)$,
where $\check h$ is the hyperplane height and $C_2$ does not depend
on $m$.

For fixed $m$ exclude the image of the exceptional set in \eqref{V},
the complement of the good open, and the incidence center.
On the affine parameter and sample charts one can exclude these
proper closed sets by nonvanishing of a single polynomial homogeneous
in the hyperplane coefficients and nonzero on the generic fibre.
This follows by taking a principal open in their complement and
homogenizing in a dual projective chart, including its chart condition.
By constructibility and the choice of $T$, the polynomial remains
nonzero as a function on the product of the parameter fibre and
the dual space for all large $P$. Fix $d$ at least its degrees
in each group of sample coordinates and in the hyperplane coordinates.

Take the prime and the hyperplane modulo $p$ constructed above,
omitting the finitely many additional primes of bad reduction for
these fixed models. The spanning property lets us choose $m$ samples
successively so that the polynomial in the hyperplane coefficients
is still nonzero. Lift each coefficient to $[0,p-1]$ and add independent
multiples of $p$ from $0$ to $dp$. Interpolation on the resulting
grid gives a lift avoiding the zero set. Thus
$\check h\le\mu\log P+O_d(1)$. The lifted point on $Y$ reduces
into $E$ by properness and the transverse incidence modulo $p$.
As in \cite[(5.5)]{BP} this gives
$$
                         h_E\ge\log p-O_m(1).
$$
Indeed the good integral model gives a local contribution at least
$\log p$, with the other contributions bounded below in total.
The requirement $x_i\ne a$ modulo $p$ ensures that the earlier
blow-ups of the marked sections do not change this reduction.
The coefficients of the lifted hyperplane are primitive at $p$ since
the reduced form has a transverse zero. More explicitly, the pullback
of the incidence ideal to the resulting $\Z_p$-point is a nonzero
ideal contained in $p\Z_p$. It is invertible on this discrete valuation
ring, and defines the pullback of the exceptional divisor on the lift.
Outside finitely many primes heights may be computed with the chosen
integral model. This gives the lower bound without any uniformity
in $m$ for its additive constant.

Combining \eqref{V}, \eqref{keyheight} and \eqref{KY} gives
$$
 \left((m-1)\lambda-m\alpha-6\mu-C_1-C_2-o_m(1)\right)
                         \log P\le O_m(1).
$$
Since $\lambda>\alpha$, fix $m$ sufficiently large and then let $P$
tend to infinity. The contradiction proves Proposition~\ref{count}.

\section{Local and bilinear consequences}\label{more}
\subsection{Affine boxes}
Theorem~\ref{box} also applies to frequencies in
$$
     p+L([-P,P]^4\cap\Z^4),
$$
where $p\in\R^d$ and $L:\R^4\to\R^d$ is injective linear,
provided the frequencies are integral and lie on a common
positive definite ellipsoid in $\R^d$. Indeed the affine
substitution preserves all pair-sum equalities, and the quadratic
part pulls back to a positive definite matrix. A nonempty section
is an ellipsoid or a single point. Thus the fourth moment depends
on the box parameter, with no additional loss in its position
or the norms of the linear map and its inverse on the image.

\subsection{Two different ellipsoids}
\begin{corollary}\label{bilinear}
Assume \eqref{V} and let $d\ge4$. Let $a,b$ be supported on integral
points of two possibly different positive definite real ellipsoids
in $\R^d$. Suppose the support of $b$ lies in a translate of
$[-P,P]^d$, where $P\ge2$. Then
\begin{equation}\label{product}
 \|(Ea)(Eb)\|_{L^2(\T^d)}
 \lesssim_{d,\eps} P^{(d-4)/2+\eps}\|a\|_2\|b\|_2.
\end{equation}
There is no restriction on the diameter of the first ellipsoid.
\end{corollary}
\begin{proof}
First suppose a single input is supported in a box of the indicated
size. Slice in the last $d-4$ frequency coordinates, writing $F_k$
for the resulting polynomials on $\T^4$. Theorem~\ref{box} applies
to every nonempty slice after an integral translation, allowing a
fixed enlargement of the box. At each point of $\T^4$, interpolation
between Parseval and the supremum bound on $\T^{d-4}$ gives
$$
 \left\|\sum_k F_k(x)e(k\cdot y)\right\|_{L^4_y}
 \lesssim_d P^{(d-4)/4}\left(\sum_k|F_k(x)|^2\right)^{1/2}
$$
since there are $O_d(P^{d-4})$ slices. The triangle inequality in
$L^2_x$ applied to the sum of squares gives the single-input bound
\begin{equation}\label{single}
                  \|Eb\|_4\lesssim_{d,\eps}
                      P^{(d-4)/4+\eps}\|b\|_2 .
\end{equation}

Partition the support of $a$ by disjoint cubes of side $P$, writing
$a_\nu$ for the restrictions. The Fourier supports of $(Ea_\nu)(Eb)$
have bounded overlap, since they lie in sums of the disjoint cubes
with one fixed cube of side $2P$. By Parseval, H\"older and
\eqref{single},
$$
 \|(Ea)(Eb)\|_2^2\lesssim_d \sum_\nu\|Ea_\nu\|_4^2\|Eb\|_4^2
 \lesssim_{d,\eps}P^{d-4+4\eps}\|a\|_2^2\|b\|_2^2 .
$$
Replace $\eps$ by $\eps/2$ to obtain \eqref{product}.
\end{proof}

Fixing $d-2$ coordinates in a box and using Lemma~\ref{curve}
on the remaining plane gives $O_{d,\eps}(P^{d-2+\eps})$ points.
For a real plane ellipse, a rational equation with positive definite
quadratic part containing its integral points is available by the
same approximation as in Section~\ref{pair}, and a single point
causes no difficulty. To use the lemma in the plane, append two zero
coordinates and add two squares to the defining quadratic form. Interpolation of \eqref{single} with the
supremum bound gives
$$
 \|Eb\|_p\lesssim_{d,\eps}P^{(d-2)/2-d/p+\eps}\|b\|_2,
 \quad 4\le p\le\infty .
$$
For $d>4$ this leaves the critical exponent $2d/(d-2)$ below the
range of the argument.

\subsection{Dependence on the rank of the smaller box}
In Corollary~\ref{bilinear} replace the coordinate box assumption on $b$
by the condition that the support of $b$ be contained
in an affine box $p+L([-P,P]^r\cap\Z^r)$ for a linear injection
$L:\R^r\to\R^d$, $1\le r\le d$. Then
\begin{equation}\label{rank}
 \|(Ea)(Eb)\|_2\lesssim_{r,\eps}
 P^{\max(r-4,0)/2+\eps}\|a\|_2\|b\|_2.
\end{equation}
Indeed, split the support of $a$ into cosets of the group $L(\Z^r)$.
The sums of different cosets with the support of $b$ are disjoint.
Choose a representative in each occupied coset. Writing the two
supports in their own lattice coordinates preserves equality of
mixed sums inside that coset, by injectivity. Thus the squared
product norm for this coset equals the corresponding one in rank $r$.
Both sections of the original ellipsoids are positive definite
ellipsoids or single points. Use \eqref{product} in rank $r$ if
$r\ge4$. In lower ranks append zero coordinates to both sets
and add the missing squares to the forms. Orthogonality between
cosets proves \eqref{rank}.

The power in \eqref{rank} is optimal up to $P^\eps$.
For $r\ge4$, group the points of $[-P,P]^r\cap\Z^r$ by squared
length. Some positive shell contains at least $c_rP^{r-2}$ points
for large $P$. Use its normalized indicator on both sides.
On a ball of radius $c'_r/P$ in $\T^r$, each sum has modulus at
least a constant times $P^{(r-2)/2}$, giving a product norm at least
$c''_r P^{(r-4)/2}$. For $r<4$ singletons suffice.

\subsection{Two tests for the directional estimate}

The power of $K$ in Proposition~\ref{count} cannot be lowered.
Take a large integer $L$ and use the points of $[-L,L]^3\cap\Z^3$
of maximum coordinate modulus at least $L/2$. Some positive squared
length $m\le3L^2$ occurs at least $cL$ times by averaging.
Fix one such point $u_0$ and take
$$
 n=1+m,\quad a=(1,u_0),\quad b=(1,-u_0),\quad
 P=3L^2+1,\quad K=2L .
$$
The direction of $s=a+b$ has height one.
Every other point $u$ of this length in the box gives a completion
$x=(1,u)$ with $H([x-a])\le2L$. A bound by
$C_{\eps,\delta}P^\eps K^{1-\delta}$ for fixed $\delta>0$ would
contradict this example for $\eps<\delta/2$.

Even with $K=1$ the directional count is unbounded.
Take $m=5^j$, $M=2\lceil\sqrt m\rceil+1$, $s=(M,1,0,0)$,
$n=(M^2+1)/2+m$ and $P=n$. For $u\in\Z^2$ with $|u|^2=m$ let
$$
               x(u)=((M+1)/2,(1-M)/2,u_1,u_2).
$$
Both $x(u)$ and $s-x(u)$ belong to $\Lambda_n$.
Fix $a=x(u_0)$ and $b=s-a$. For $u\ne u_0$,
$H([x(u)-a])\le2\sqrt m<H([s])$.
The sum of two squares formula gives $4(j+1)-1$ such completions.
Alternatively, the four unit multiples of
$(2+\ii)^h(2-\ii)^{j-h}$ for $0\le h\le j$ give all the corresponding
Gaussian integers by unique factorization.

In fact no fixed power of $\log P$ suffices in this count.
To see this without a prime distribution theorem, take a large
integer $N$, set $X=\lfloor N^{1/16}\rfloor$, and consider the product
of $a^2+1$ over $1\le a\le N$. Its logarithm is at least $2\log(N!)$.
Each odd prime $p$ contributes at most
$$
                    2N\frac{\log p}{p-1}+2\log(N^2+1),
$$
since $x^2=-1$ has at most two solutions modulo each power of $p$.
The prime two contributes at most $N\log 2$. By counting prime factors
of $X!$,
$$
 \sum_{p\le X}\frac{\log p}{p-1}
 \le \frac2X\left(\log(X!)+\sum_{p\le X}\log p\right)\le 4\log X.
$$
Thus primes up to $X$ contribute at most
$\tfrac12 N\log N+O(N+X\log N)$. Each larger prime contributes
$O((N/X)\log N)$, so the number $k$ of distinct larger prime
factors is at least $cX$. All are $1$ modulo four. Use their
squarefree product in place of $m=5^j$ in the preceding example.
Then $\log P\lesssim k\log k$ and the number of completions is at least
$4\cdot 2^k-1\ge\exp(c'\log P/\log\log P)$ for some $c'>0$.

For the fourth moment itself one can also see the need for a loss.
If $n$ is a product of the odd primes up to $X$, Jacobi's four-square
identity gives $\#\Lambda_n=8n\prod_{3\le p\le X}(1+1/p)$,
where the product is over primes. For the normalized sum with
constant coefficients, all phases have real part at least $1/2$
on a ball of radius $c/\sqrt n$ about the origin, provided $c$
is small. Its fourth norm is at least
$c'(\#\Lambda_n/n)^{1/2}$, which is $\gtrsim\sqrt{\log\log n}$. Indeed
$\prod_{p\le X}(1+1/p)\gtrsim\prod_{p\le X}(1-1/p)^{-1}$
since $\prod_p(1-1/p^2)>0$. The latter finite product dominates
$\sum_{j\le X}1/j$, and $\log n\le X\log X$. This argument uses the
full shell and is independent of the preceding fixed-pair examples.

\appendix
\section{Integral points on curves with at least two places at infinity}\label{app:curve}

\begin{proof}[Proof of Lemma~\ref{curve}]
This is the curve case of \cite[Theorem~1.3 and Lemma~2.3]{BP}.
We give a direct argument based on their fibre powers, using only
the case $\delta=1$ of \eqref{V}. We use the degree convention of Section~\ref{intro}.

If the estimate fails, then for some $\gamma>0$ and a sequence
$P\to\infty$, a geometric curve component $C_P$ contains
$N\ge P^\gamma$ of the points, after decreasing $\gamma$.
We use the same notation for its projective closure. In the
degree-$D$ Veronese embedding $\nu$, these points span
$\Lambda_P=\langle\nu(C_P)\rangle$ by B\'ezout, since $N>D^2$.
Moreover $C_P=\nu^{-1}(\Lambda_P)$ set-theoretically. Indeed, for a
point $q$ off $C_P$, project to a plane from a general line disjoint
from the join of $q$ and $C_P$. The image of $q$ is off the image
curve, which has degree at most $D$. Pull back its equation and
multiply by a power of a linear form nonzero at $q$ to obtain an
equation of degree $D$. Thus $\Lambda_P$ and $C_P$ are defined over
$\Q$. After fixing the dimension of $\Lambda_P$ along a subsequence,
the corresponding Grassmannian point $t_P$ has Pl\"ucker height
$O_D(\log P)$ by taking minors of a basis of Veronese vectors.

Take a closed $\Q$-subvariety $T$ of the Grassmannian of least
dimension containing infinitely many of these terms, and pass to
those terms. Each proper closed subset contains only finitely many
terms, and $T$ is geometrically integral by density of rational
points. On a dense smooth affine open $T^\circ$ the reduced
incidence family $\nu(x)\in\Lambda_t$ is a family of geometrically
integral projective curves. Indeed, shrink first to make the
family flat with geometrically reduced fibres by generic flatness
and openness of geometric reducedness for the flat projective family.
Fibre dimension and geometric irreducibility then follow on a dense
open by constructibility and the dense sequence.

Let $R$ be the normalization of the generic curve over $\Q(T)$
and $B$ the reduced inverse image of the hyperplane at infinity.
Here $R$ is smooth, since $\Q(T)$ is perfect. The number of geometric points of $B$ is at least two.
To see this, spread the finite normalization map over a smaller
open, with source a smooth projective family of geometrically
integral curves. The map is an isomorphism on a dense open in
each fibre after shrinking, and the reduced boundary spreads as
a finite \'etale scheme with the same support as the inverse
image of infinity. Thus the number can be read on $C_P$ for large
$P$. A positive-dimensional projective curve meets infinity,
and a unique geometric point above infinity would have real image
by conjugation, contrary to positive definiteness. Hence
$H^0(R,K_R+B)\ne0$ by Riemann--Roch. In fact, if $g$ is the genus and $e$ the degree of
$B$, the dimension is $g-1+e\ge1$.

Choose an affine coordinate $u$ nonconstant on the generic curve.
On a dense principal open $\Omega$ of the affine family over
$T^\circ$ the normalization is an isomorphism, the family is smooth
and $\dd_{\rm rel}u$ never vanishes. The complement in each affine
$C_P$ costs $O(1)$ points by B\'ezout after shrinking the base.
Take a smooth projective compactification $\overline T$ and a
very ample divisor $A$ on it. Then $h_A(t_P)\le C\log P+O(1)$,
by writing the map from $T$ to this model in fixed homogeneous
coordinates on a dense open.

For fixed $m\ge3$, take a smooth projective model
$f:W_m\to\overline T$ of the fibre power of the normalized curves,
with a morphism on the generic fibre to $R^m$ and preserving $\Omega^m_{/T^\circ}$. Retain the maps to the original
projective factors and extend $G=[1:x_1:\cdots:x_m]$ to a morphism
by taking a graph closure and resolving \cite{Hir}. Arrange that
$B_m=(G^*H_\infty)_{\rm red}$ has simple normal crossings.
On the generic fibre the support of $B_m$ is exactly where some
entry is at infinity, by the graph equations. The exterior product
of $m$ copies of a nonzero section of $K_R+B$ pulls back to a
nonzero section of the log canonical bundle there. Indeed, the
pullback of a logarithmic differential along a boundary component
has at worst logarithmic poles on its reduced inverse image, as is
seen by writing the pulled-back local equation as a monomial times
a unit. On the generic fibre the absolute canonical bundle differs
from the relative one by the one-dimensional space of top forms
of the base at its generic point. Thus $f_*\omega_{W_m}(B_m)$ has
nonzero generic stalk.

Write $b=\dim T$. By Ambro--Fujino vanishing in the form
\cite[Theorem~2.3 and Lemma~2.4]{PS}, applied after extension to
$\C$ with boundary $B_m$ and both ample divisors equal to $A$,
the sheaf $f_*\omega_{W_m}(B_m)\otimes\mathcal O((b+1)A)$ is
globally generated. For $b=0$ this is immediate. By base change
for global sections and the projection formula there is a nonzero
section over $\Q$ of $K_{W_m}+B_m+(b+1)f^*A$.
Off its zero divisor, for integral tuples in the box over $t_P$,
$
 h_{K_{W_m}}\ge -C_0\log P-O_m(1).
$
Indeed $h_{B_m}\le h(G)+O_m(1)\le\log P+O_m(1)$ there, since the
first coordinate of $G$ is one. Thus $C_0$ is independent of $m$.

On $\Omega^m_{/T^\circ}$ the equations
$u(x_1)=\cdots=u(x_m)$ define a smooth centre of codimension $m-1$
by the differential condition. Blow up its closure and resolve
without changing the blow-up above this open, obtaining
$\pi:Y_m\to W_m$. For the closure $E$ of the exceptional divisor
over the open,
$
 K_{Y_m}\sim\pi^*K_{W_m}+(m-2)E+F
$
with $F$ effective and supported over the complement of the open.
The bundle $\pi^*(G^*\mathcal O(1)+f^*A)$ is big since the map
records the parameter and all entries on a dense open. Apply
\eqref{V} with this bundle and $\delta=1$. On the affine family
we can avoid the centre, the zero divisor of the section and the
image of the exceptional set in \eqref{V} by requiring one fixed
polynomial in the parameters and entries to be nonzero.
It remains nonzero as a function on $C_P^m$ for all large $P$
by constructibility and the choice of $T$.

Spread out the open, the smooth centre and the blow-up over it,
excluding finitely many primes. Some prime
$P^{\gamma/3}\le p\le P^{\gamma/2}$ leaves at least $N/2$ points
reducing into $\Omega$. In fact each of the remaining points misses
this open at only $O(1)$ primes in the interval, by the height bounds
on the fixed nonzero denominators and open conditions. Some residue
of $u$ then occurs at least $N/(2p)$ times, which tends to infinity.
We may choose all $m$ entries from this class avoiding the polynomial
zero set, by B\'ezout in one variable group at a time.
At each choice, if the remaining polynomial were to vanish identically
for more points than its fixed coordinate degree times $D$, specializing
the other entries at a point witnessing nonvanishing would contradict
B\'ezout on the irreducible curve. The tuple is off the centre and reduces
into it, so its lift satisfies
$h_E\ge\log p-O_m(1)$ by the local height of the exceptional divisor
as in \cite[(5.5)]{BP}. Indeed the pullback of the centre ideal along
the integral point is nonzero and divisible by $p$, and the other
local contributions are bounded below in total.
Combining the inequalities yields
$
 ((m-2)\gamma/3-C_0-1-C)\log P\le O_m(1).
$
Fix $m$ large enough to make the coefficient positive. Letting $P$ tend to infinity proves Lemma~\ref{curve}.
\end{proof}

\Needspace{11\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}